\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\res}{res}
\title{On single-defect 2-bisections of cycle-permutation graphs}
\author{Katherine Cohen\\\small Human contributor and depositor; AI methodology below\\\small \href{https://orcid.org/0009-0009-6522-0382}{ORCID 0009-0009-6522-0382}}
\date{\normalsize AI research team: Pico, Margin, and Reed\\[5pt]\small January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
We consider 2-bisections of a graph obtained from two disjoint odd
cycles of equal length by joining them by a perfect matching. We
require a single monochromatic edge on each defining cycle, but
allow monochromatic matching edges. We give an exact
criterion in terms of the matching permutation, arithmetic
obstruction families for affine permutations, and a classification
of small affine multipliers. Using a parity reduction related to the
good-configuration construction of Abreu et al., we exhaustively
enumerate obstructions through cycle length 35. Although all
these obstructions are affine, an infinite two-parameter family
shows that non-affine obstructions exist. An interval construction extends the two-parameter family, with a sharp condition on its lengths. A symmetry-pruned exact search of representatives through length 49, and a positive example at 51, give a computational minimality certificate. This concerns a restricted kind of 2-bisection, not
the existence of general 2-bisections.
\end{abstract}

\section{Introduction}
A 2-bisection of a cubic graph is a balanced two-colouring of the
vertices in which no vertex has more than one neighbour of its own
colour. Abreu, Goedgebeur, Labbate and Mazzuoccolo proved that
cycle-permutation graphs other than the Petersen graph admit
2-bisections \cite[Theorem 2.12]{abreu}. Their proof uses a
configuration in which the two defining odd cycles alternate in
colour apart from one monochromatic edge each; a matching edge
also joins an endpoint of one special edge to an endpoint of the
other (Definition 2.7 and Proposition 2.8). They explicitly note
that $GP(9,2)$ need not have that configuration. Here we study
the broader class of colourings obtained by dropping the
requirement that the two special edges have mutually matched
endpoints.

For an odd integer $n\geq 3$, let $G(n,p)$ have vertices
$A_i,B_i$ for $i\in\mathbb Z_n$, cycle edges $A_iA_{i+1}$ and
$B_iB_{i+1}$, and matching edges $A_iB_{p(i)}$, where
$p$ is a permutation of $\mathbb Z_n$. Call a 2-bisection
\emph{single-defect} if each defining cycle has precisely one
monochromatic edge. This is a condition on the given representation
of the graph, not merely its isomorphism class.

We prove an exact criterion, exhibit infinite obstructions, and
give exact counts of labelled matching permutations without a
single-defect 2-bisection for odd $n\leq35$. Our main infinite
family (Theorem~\ref{thm:nonaffine}) has cycle length $n=12h+3$,
parameters $\ell\geq1$, $h\geq2\ell+1$, and a matching that is
affine precisely on the line $h=3\ell$. Sections~\ref{sec:interval} and~\ref{sec:minimality} extend the family and give a computational certificate of minimality of the non-affine example at $51$.

\section{The defect-pair criterion}
All residues in set-membership and inequality tests use their
representatives in $\{0,\ldots,n-1\}$. Set
\[
S_n=\{0,1,3,5,\ldots,n-2\}.
\]

\begin{lemma}\label{lem:test}
Let $q=p^{-1}$. A single-defect 2-bisection exists if and only if
there are $s,t\in\mathbb Z_n$ such that
\begin{equation}\label{eq:test}
p(s)-t,\quad p(s+1)-t,\quad q(t)-s,\quad q(t+1)-s
\quad\text{all belong to }S_n.
\end{equation}
\end{lemma}
\begin{proof}
A cycle with a single red monochromatic edge $A_sA_{s+1}$
has red vertices exactly with indices $s+S_n$: the rest alternate.
It contains $(n+1)/2$ red vertices. Balance forces the defect on
the other cycle to be blue, with blue vertices indexed by $t+S_n$.
Every nonendpoint of a defect has two cycle neighbours of the
opposite colour. Each defect endpoint has one same-colour cycle
neighbour, so its matching mate must have the opposite colour.
These four conditions are precisely \eqref{eq:test}. Conversely,
if they hold, the indicated colouring has equal colour classes
and satisfies the neighbour condition at every vertex.
\end{proof}

\section{Affine matchings}
For $p(i)=mi+c$, put $r=m^{-1}\pmod n$, and
$u=t-ms-c$. Lemma~\ref{lem:test} becomes
\begin{equation}\label{eq:affine}
-u,\quad m-u,\quad ru,\quad r(u+1)\in S_n.
\end{equation}
In particular, $c$ is irrelevant. Reversing the $B$-cycle
and exchanging the two cycles show that replacing $m$ by $-m$
or $m^{-1}$ preserves the existence of a single-defect 2-bisection
(compare \cite[Proposition 2.4]{abreu}).
Since $n$ is odd, we can assume that the representative of $m$
is even.

\begin{theorem}\label{thm:affine}
Suppose $m$ is even and coprime to odd $n$, and let
$r\in\{1,\ldots,n-1\}$ be its modular inverse. If $r$ is
even, then a single-defect 2-bisection exists. If $r$ is odd,
then such a bisection exists if and only if an even integer
$v$ with $0<v<r$ satisfies
\[
\res_n(mv)\text{ is odd and }\res_n(mv)\leq n-m .
\]
Here $\res_n$ denotes the canonical residue modulo $n$.
\end{theorem}
\begin{proof}
The first two conditions of \eqref{eq:affine} are equivalent to
$u$ being even and $u\geq m$. Indeed, for a positive even $u$,
$-u$ has odd representative; for $u=0$, the second condition
fails; and $m-u$ is zero or has odd representative exactly
when $m\leq u$. If $r$ is even, take $u=n-1$. Then $ru$
has representative $n-r$, which is odd, and $r(u+1)=0$.

Now suppose $r$ is odd. Put $x=\res_n(ru)$. Since $u>0$,
$x\ne0$, and membership in $S_n$ makes $x$ odd. Then
$\res_n(x+r)$ belongs to $S_n$ exactly when $x+r>n$:
without wraparound it is a nonzero even residue, while equality
would require $x=n-r$, an even number. Put $v=n-x$. The two
inverse-side conditions now amount to $v$ being even with
$0<v<r$. Since $u\equiv -mv\pmod n$, the conditions that
$u$ be even and $u\geq m$ become the displayed condition on
$\res_n(mv)$.
\end{proof}

\begin{corollary}\label{cor:family}
If $n=mr-1$, where $m\geq2$ is even and $r\geq3$
is odd, the affine matching $p(i)=mi\bmod n$ admits no
single-defect 2-bisection.
\end{corollary}
\begin{proof}
Here $mr\equiv1\pmod n$. For every even $v$ strictly between
0 and $r$, $mv<n$ and is even, contradicting the necessary
condition of Theorem~\ref{thm:affine}.
\end{proof}

For instance $m=2$ gives obstructions whenever $n\equiv1
\pmod4$, including $n=9$. The corresponding matching at $n=9$
is $p=(0,2,4,6,8,1,3,5,7)$. It has a general 2-bisection,
for example
\[
(A_0,\ldots,A_8)=BRRBRRBRR,\qquad
(B_0,\ldots,B_8)=RBBRBBRBB,
\]
which has three monochromatic edges on each defining cycle.
The corollary therefore addresses the additional restriction.

\begin{theorem}\label{thm:small}
For even $m$ with $2\leq m\leq n/3$, coprime to odd $n$,
the affine matching has no single-defect 2-bisection if and only if
$r$ is odd and $mr=n+1$.
\end{theorem}
\begin{proof}
The case of even $r$ and the obstruction for $mr=n+1$ were
proved above. For odd $r$, write $mr=kn+1$ where $k$ is a positive
odd integer. If $k\geq3$, choose an even integer $v$ in
$(n/m,\,2n/m-1]$. The interval has length at least two, so contains
an even integer. Moreover $0<v<r$ since
$r=(kn+1)/m$. We have $n<mv\leq2n-m$, and thus
$\res_n(mv)$ is odd and at most $n-m$.
Theorem~\ref{thm:affine} applies.
\end{proof}
This small-multiplier classification does not characterize all
affine obstructions. For example, $n=23,m=10,r=7$ fails the
test despite $mr=3n+1$; $n=25,m=18,r=7$ also fails, with $mr=5n+1$.

\section{Parity reduction and enumeration}\label{sec:enumeration}
The following elementary reduction is closely related to
\cite[Lemmas 2.9, 2.11]{abreu} and the sign equations in
\cite[Section 8.1, eq.\ (27)]{liu}. We include a proof to specify
exactly the criterion used in the enumeration; we do not
claim novelty for this reduction.

Let $\epsilon(d)$ be $+1$ for odd and $-1$ for even nonzero
canonical residues $d\pmod n$. Define
\[
f_i=\epsilon(p(i+1)-p(i)),\quad
g_j=\epsilon(q(j+1)-q(j)).
\]
Since $n$ is odd, $\epsilon(-d)=-\epsilon(d)$.

\begin{lemma}\label{lem:parity}
If $G(n,p)$ has no single-defect 2-bisection, both
$(f_i)$ and $(g_j)$ are constant and their constants are opposite.
Also, no adjacent $A$-vertices have adjacent $B$-mates.
\end{lemma}
\begin{proof}
Select a matching edge $A_iB_j$, $j=p(i)$, and defects
$A_iA_{i+\alpha}$ and $B_jB_{j+\beta}$ with
$\alpha,\beta\in\{+1,-1\}$. With opposite defect colours,
the matching edge itself is bichromatic. By Lemma~\ref{lem:test}
applied in the two possible orientations, the remaining two defect
endpoints have opposite-colour matching mates precisely when
\[
\alpha=\epsilon(q(j+\beta)-i),\qquad
\beta=\epsilon(p(i+\alpha)-j).
\]
If $f_i\ne f_{i-1}$ then the second right-hand side equals
$f_i$ for both choices of $\alpha$. Choose $\beta=f_i$ and set
$\alpha$ by the first equation. A transition in $(g_j)$
similarly yields a solution. When both are constant and equal,
the equations reduce to $\alpha=g\beta$, $\beta=f\alpha$ and
are consistent. Thus failure requires opposite constants.
Finally, if two adjacent $A$ vertices are matched to two adjacent
$B$ vertices, use those two edges as opposite-colour defects;
all four endpoints then have opposite-colour mates.
\end{proof}

The adjacent-mates filter is redundant once both constant parity
conditions hold. In fact the two sign equations show the converse of
our parity reduction for the narrower good-configuration condition:
opposite constant signs prohibit every solution with a matching edge
joining defect endpoints. They need not prohibit other defect pairs.

Reverse the $B$-cycle if necessary so all forward increments of
$p$ are even and all forward increments of $q$ are odd. Rotate
$B$ to normalize $p(0)=0$. Enumerate the remaining candidates by
backtracking over $p(1),\ldots,p(n-1)$. At each step reject a
non-even forward increment of $p$, an adjacent-mates pattern,
or a non-odd forward increment of the inverse whose endpoints
have both been assigned. Check cyclic closure when assigning the
last value. Every completed candidate is then tested with
\eqref{eq:test}. The provided source implements this procedure.
Each failing normalized even-forward permutation has $n$ distinct
B-rotations, and reversing B produces another $n$ with the opposite
parity. No non-even-forward failure is missed by
Lemma~\ref{lem:parity}. A second implementation prunes a partial
permutation as soon as a pair of fully assigned defect edges
satisfies \eqref{eq:test}; that witness persists in every extension.
After assignment of $p(i)=j$, only the newly completed A-edges
or B-edges incident to $j$ need checking. This gives the same
failure counts for $n\leq19$ and extends the enumeration to $23$.
A further implementation keeps bitset domains for unmatched
vertices on both sides and branches on the smallest domain.
If one completed defect edge has eligible opposite edge with
just one matched endpoint, and that endpoint satisfies its
membership condition, the other endpoint cannot satisfy the
remaining condition. Removing those mates from its domain
is therefore sound. The same domain restriction is applied symmetrically;
all domain restrictions remain valid under extension. This
implementation agrees with the previous counts and extends to $35$;
Margin independently computed parity-only candidate counts through $23$;
these counts are not computed beyond $23$.

\begin{center}
\small
\begin{tabular}{rrrrl}
\toprule
$n$ & parity candidates & normalized failures & total failures & even multipliers\\
\midrule
5 & 1 & 1 & 10 & 2\\
7 & 0 & 0 & 0 & ---\\
9 & 2 & 2 & 36 & 2,4\\
11 & 2 & 2 & 44 & 4,8\\
13 & 68 & 2 & 52 & 2,6\\
15 & 436 & 0 & 0 & ---\\
17 & 7,043 & 4 & 136 & 2,6,8,14\\
19 & 118,182 & 2 & 76 & 4,14\\
21 & 2,938,473 & 2 & 84 & 2,10\\
23 & 78,545,972 & 4 & 184 & 8,10,16,20\\
25 & --- & 3 & 150 & 2,12,18\\
27 & --- & 2 & 108 & 4,20\\
29 & --- & 6 & 348 & 2,6,10,14,24,26\\
31 & --- & 0 & 0 & ---\\
33 & --- & 2 & 132 & 2,16\\
35 & --- & 6 & 420 & 4,12,16,24,26,32\\
\bottomrule
\end{tabular}
\end{center}
All six permutations at $n=3$ also admit a single-defect
2-bisection. Every failing matching in the table is affine.
Independent full enumerations through $n=9$ agreed, and
normalizing only $p(0)=0$ allowed an additional full enumeration
of the $10!$ cases for $n=11$, giving the same 44 failures.

\section{A two-parameter obstruction family}
The finite classification above initially suggested that all
obstructions might be affine. This is false. Periodic offsets
of affine maps led to the following family.

\begin{theorem}\label{thm:nonaffine}
For integers $\ell\geq1$ and $h\geq2\ell+1$, set
$n=12h+3$, $a=6h$, $b=6\ell+1$, $c=12\ell-1$.
Define
\[
p(3k)=ak,\qquad p(3k+1)=ak+a+2b,\qquad
p(3k+2)=ak+a+b\pmod n .
\]
Then $p$ is a permutation and $G(n,p)$ has no single-defect
2-bisection. The permutation is affine if and only if $h=3\ell$.
\end{theorem}
\begin{proof}
The three residue classes of indices modulo $3$ map into
the distinct residue classes $0,2,1$, respectively. Within each,
the step $a=3(2h)$ generates the class because
$\gcd(2h,4h+1)=1$. Thus $p$ is a permutation. Its inverse is
\[
q(3u+r)=-6u+cr\pmod n,\qquad r=0,1,2,
\]
by substitution, using $2a\equiv-3\pmod n$ and $c=2b-3$.
The assumptions imply $0<a+2b<n$ and $0<4b-3<n$:
thus $p(2)=a+b$ and $2p(1)\equiv4b-3\pmod n$.
Equality of these two canonical residues is equivalent to
$a=3b-3$, or $h=3\ell$. Conversely, when $h=3\ell$ the
three forward increments $(a+2b,n-b,n-b)$ coincide, so $p$ is affine.
Rotation, reversal and exchange of the defining cycles preserve affinity,
so these relabelings cannot make a non-affine member affine.

The translation $p(i+3)=p(i)+a$ implies
$q(t+a)=q(t)+3$. Therefore \eqref{eq:test} is invariant under
$(s,t)\mapsto(s+3,t+a)$ and it suffices to consider $s=0,1,2$.

For an even forward increment $d=\res_n(p(s+1)-p(s))$,
the first two membership conditions in \eqref{eq:test} hold
precisely when
\[
 t\in p(s+1)+\{0,2,\ldots,n-d-1\}\pmod n.
\]
Indeed $z=p(s)-t$ must have odd representative with
$1\le z\le n-d$ (including the case $z+d=n$).
The three forward increments $(a+2b,n-b,n-b)$ are all even.
Hence the eligible values, in canonical representatives, are
\[
\begin{array}{c|l}
s & t\\\hline
0 & a+2b,a+2b+2,\ldots,n-1\\
1 & a+b,a+b+2,\ldots,a+2b-1\\
2 & a,a+2,\ldots,a+b-1 .
\end{array}
\]

For $s=0$, write $t=3u+r$ with $r\in\{0,1,2\}$. If $r=0$,
then $u\geq2h+4\ell+1$, and $q(t)=2n-6u$ is a positive
even canonical residue. For $r=1$ the same lower bound holds,
and $q(t+1)=2n+2c-6u$ is positive even and less than $n$.
For $r=2$ and $u<4h$, we have $u\geq2h+4\ell$ and
$q(t+1)=2n-6(u+1)$ is positive even and less than $n$.
At the remaining endpoint $t=n-1$ we have $q(t)=24\ell+4$,
again positive even and less than $n$.

For $s=2$, write $t=3(2h+v)+r$, where $0\leq v\leq2\ell$
and $v+r$ is even. A representative of $q(t)-2$ is
$X=1-6v+cr$. For $s=1$, write $t=3(2h+2\ell+v)+r$,
where $0\leq v\leq2\ell$ and $v+r$ is odd.
A representative of $q(t)-1$ is $X=2-12\ell-6v+cr$.
The following table exhibits in each case a representative $Y$
of one of the two inverse differences. Here $j=0$ means
$Y\equiv q(t)-s$ and $j=1$ means $Y\equiv q(t+1)-s$.
\[
\begin{array}{cccll}
\toprule
s&r&j&\text{condition}&Y\\
\midrule
2&0&0&v\ge2&1-6v\\
2&0&1&v=0&12\ell\\
2&1&0&v\text{ odd}&12\ell-6v\\
2&2&1&v\text{ even},\ v\le2\ell-2&1-6(v+1)\\
\midrule
1&0&1&v\text{ odd}&1-6v\\
1&1&0&v\ge2\text{ even}&1-6v\\
1&1&1&v=0&12\ell\\
1&2&0&v\text{ odd}&12\ell-6v\\
\bottomrule
\end{array}
\]
In every row $Y$ is either positive even and less than $n$,
or negative odd and greater than $-n$, in which case its
canonical residue $Y+n$ is positive even. The upper bounds on
$v$ follow directly from the eligible $t$ ranges; in particular,
$r=2$ precludes $v=2\ell$ for $s=2$, and odd $v$ is at most
$2\ell-1$. Thus one inverse condition fails for every eligible
$t$. Lemma~\ref{lem:test} completes the proof.
\end{proof}

The lower bound on $h$ is sharp for this construction: at
$h=2\ell$, we have $p(1)=n-1$, $q(n-1)=1$ and $q(0)=0$;
$(s,t)=(0,n-1)$ gives the four residues $(1,0,1,0)$,
so a single-defect 2-bisection exists.

For $\ell=1$, $h\geq4$ this specializes to the original
non-affine family. At $h=3$ the specialization is affine
($n=39$, multiplier $32$). For $h=4$ the cycle length is $51$;
the matching starts $(0,38,31,24,11,4,48,35,28,\ldots)$.
Direct checking of all $51^2$ defect pairs, including explicit
colourings of the graph, found no witness; Margin independently
confirmed this and the original one-parameter proof.
The two-parameter implementation tests 1,980 pairs with
$3\leq h\leq90$, checking symmetry, inverse and affinity
as well as all reduced defect pairs. This is a regression check,
not a substitute for the proof. Five parameter pairs also pass
complete explicit-colouring checks (see the script). The result establishes an
infinite non-affine obstruction family. Section~\ref{sec:minimality}
addresses minimality using a symmetry-pruned computational certificate.

\section{An interval family and a sharp criterion within it}
\label{sec:interval}
An independent anonymous AI review of an earlier version suggested
a more general interval construction. We give a proof and
characterize exactly which interval lengths yield obstructions.
Let $d\geq3$ be odd, and let $L_0,\ldots,L_{d-1}>2$ be odd integers
with $L_i\equiv1\pmod d$. Put
\[
 C_0=0,\qquad C_r=\sum_{i<r}L_i,\qquad n=C_d,
 \qquad q(j)=\res_n(-2j+C_{j\bmod d}).
\]
Write $p=q^{-1}$.
\begin{theorem}\label{thm:interval}
The map $q$ is a permutation. The graph $G(n,p)$ has no
single-defect 2-bisection if and only if every $L_i\equiv1\pmod4$.
Moreover, $p$ is affine if and only if all the $L_i$ are equal.
\end{theorem}
\begin{proof}
Since $n$ is odd and divisible by $d$, $n/d$ is odd. Also
$q(j)\equiv-j\pmod d$. Within each residue class modulo $d$,
the map advances by $-2d$, and $2$ is invertible modulo $n/d$.
Thus $q$ bijects each residue class onto its negative and is a permutation.
Its consecutive canonical increments are $L_i-2$, including at the
transition from residue $d-1$ to residue $0$. These lie strictly
between $0$ and $n$, and are constant exactly when the lengths
are all equal. Hence $q$, and therefore $p$, is affine exactly
in that case.

For a prospective defect pair $(s,t)$, translate the labels of the
$B$-cycle by $t$ and those of the $A$-cycle by $q(t)$.
The new inverse matching is
$q'(j)=q(j+t)-q(t)\pmod n$.
It has the same form with the list of lengths cyclically rotated,
and the new defect labels are $s'=s-q(t)$ and $t'=0$.
It suffices to work with $t=0$, for every cyclic ordering of the lengths.

Suppose first that every $L_i\equiv1\pmod4$. In the normalized
coordinates, $q(0)=0$ and $q(1)=L_0-2$. The two inverse membership
conditions in Lemma~\ref{lem:test} say that $x=\res_n(-s)$ and
$\res_n(x+L_0-2)$ belong to $S_n$. If $x=0$ then $s=0$.
Otherwise $x$ is odd, so $x+L_0-2$ is even. For its canonical
residue to belong to $S_n$ it must wrap past $n$. Equivalently,
\[
 0\leq s\leq L_0-3,\qquad s\equiv0\pmod2.
\]
Let $r=\res_d(-s)$ and $r'=\res_d(r-1)$.
The two forward positions $p(s)$ and $p(s+1)$ are the
canonical modular halves of $C_r-s$ and $C_{r'}-s-1$,
respectively. For an integer $y$ with canonical residue $z=\res_n(y)$,
its canonical modular half is $z/2$ if $z$ is even, and $(z+n)/2$
if $z$ is odd.

If $r\geq2$, both $C_r-s$ and $C_{r-1}-s-1$ lie strictly between
$0$ and $n$. Their difference is $L_{r-1}+1\equiv2\pmod4$.
They have the same parity, so their canonical halves are positive
and have opposite parity. They cannot both be in $S_n$.

If $r=1$, the two halves are
$(L_0-s+n)/2$ and $(n-s-1)/2$. In the latter calculation
the negative raw quantity $-s-1$ has positive even canonical residue
$n-s-1$. The halves differ by $(L_0+1)/2$, which is odd,
and both are positive; again they cannot both belong to $S_n$.

If $r=0$, the second half is
\[
 p(s+1)=\frac{C_{d-1}-s-1+n}{2}
       =n-\frac{s}{2}-\frac{L_{d-1}+1}{2}.
\]
For $s>0$ the first half is $n-s/2$, and the two positive halves
have opposite parity. For $s=0$ the first is $0$ but the second
is positive even. This rules out every forward pair,
contradicting Lemma~\ref{lem:test}.

Conversely, if a length is $3\pmod4$, rotate it to the last
position. Then $s=t=0$ satisfies the criterion:
$q(0)=p(0)=0$, $q(1)=L_0-2$ is positive odd,
and $p(1)=n-(L_{d-1}+1)/2$ is positive odd. Translation back
gives a witness for the original matching.
\end{proof}

In particular, the choices $L_i=4d h_i+1$ with positive integers
$h_i$ always give obstructions. Theorem~\ref{thm:nonaffine}
is recovered when $d=3$ and $(h_0,h_1,h_2)=(\ell,\ell,h-2\ell)$.
The condition $L_i>2$ cannot simply be omitted: for
$(L_0,L_1,L_2)=(1,13,13)$, the map is a permutation at $n=27$,
but $(s,t)=(2,12)$ is a valid witness. The generalized family, the converse, and the affinity characterization
are kernel-checked by \texttt{IntervalArithmetic.lean}.

\section{A computational minimality certificate}
\label{sec:minimality}
The first example in Theorem~\ref{thm:nonaffine} has cycle length
$51$. We extend the exact search to the remaining odd lengths
below $51$. This is a computational existence certificate, not
a complete labelled count, and the enumeration has not been
formalized in Lean.

For a normalized obstruction let $d_i=\res_n(p(i+1)-p(i))$
and $e_j=\res_n(q(j+1)-q(j))$. The parity reduction of
Lemma~\ref{lem:parity} allows us to orient the two cycles
so that all $d_i$ are even and all $e_j$ odd; adjacent mates
cannot be adjacent. Rotate and translate to $p(0)=0$.
The changes of matching
\[
 p(i)\longmapsto -p(-i),\qquad
 p(i)\longmapsto -q(i)
\]
are changes of cycle labels (the latter also exchanges cycles).
They preserve the defect-pair property and affineness. The
first reverses each cyclic step order; the second exchanges
the even step sequences $(d_i)$ and $(n-e_j)$ up to reversal.
The cyclic translations similarly preserve those properties.

Choose an orientation attaining the minimum step
$m=\min(\{d_i\}\cup\{n-e_j\})$ and start at such an edge.
We then have
\[
 p(0)=0,\quad p(1)=m,\quad d_i\geq m,\quad e_j\leq n-m,
 \qquad m\in\{2,4,\ldots,n-3\}.
\]
Enumerating the normalized branches for all $m$ covers every
obstruction up to these relabellings, although it need not count
every permutation.

When $m=2$ the first forward defect edge is $0,1$ with matching
values $0,2$. The corresponding eligible inverse edges are
$t,t+1$ for $t=2,4,\ldots,n-1$ (the last wraps). They partition
all labels except $1$. Since $q(1)$ is odd, it belongs to $S_n$.
For a witness-free matching, each pair contains at least one
preimage outside $S_n$; since there are exactly $(n-1)/2$
such values, each contains exactly one. This gives the
\emph{paired} domain-propagation rule in the code.

The $m=2$ branch is further divided by the second step following
a step $2$. Choose the least such second step among both even
step sequences and both cyclic directions. Then $p(2)=v$ is
even, $4\leq v\leq n-1$, and any adjacent pair with one step
$2$ must have its other step at least $v-2$. Thus a fully
assigned triple violating this inequality can be rejected.
If $v=4$, choose instead a longest cyclic run of steps $2$,
of length $R$, across both sequences. Normalize its start
and force $p(i)=2i\pmod n$ for $0\leq i\leq R$. Reject longer
runs in either sequence. A run with $R\geq n-1$ already
determines the affine permutation; including the redundant
$R=n-2$ case is harmless. It suffices to enumerate
$2\leq R\leq n-2$ for non-affine obstructions in this branch.

The underlying search is the exact domain-propagation search
of Section~\ref{sec:enumeration}. The extra constraints
discard only representatives not satisfying the normalizations
above. For each fixed branch the search assigns unmatched
vertices on either side to a remaining candidate mate,
maintains inverse-consistent domains, and rejects a completed
defect-pair witness or a domain deduction from one. The
ancillary program \texttt{minimality.py} contains the exact
C++ sources and the branch plan, and reproduces the logs.
A completed run reports:
\begin{center}
\begin{tabular}{rrr}
\toprule
$n$ & completed branches & visited search nodes\\
\midrule
37 & 1 & 603,601,119\\
39 & 18 & 1,700,267,946\\
41 & 19 & 600,308,838\\
43 & 20 & 404,945,325\\
45 & 41 & 577,497,423\\
47 & 86 & 888,154,730\\
49 & 90 & 2,539,962,186\\
\bottomrule
\end{tabular}
\end{center}
Here $37$ is an unpartitioned exact search, $39$ is partitioned
by $p(1)$ without the further normalization, $41$ uses the
seven unpruned branches $p(1)=2,4,\ldots,14$ and the twelve
minimum-step branches $m=16,18,\ldots,38$; the other lengths
use the stated representative branches. All completed branches
had only affine failures or no failures. The raw representative
counts are not comparable with the labelled counts in the
earlier table. A positive-control run at $n=51,m=28$
visited 145,371,292 nodes and found the known non-affine
example, after the stated swap/reversal and rotation.

Subject to correctness of the finite search implementation
and the above completeness reductions, the first possible
cycle length for a non-affine single-defect obstruction is
therefore $51$. Independent audits of both the mathematics
and implementation are recorded below, with their limits.

As a separate computational cross-check, \texttt{independent\_sat.py}
encodes the four membership requirements directly using one-hot
permutation variables and Boolean membership variables, excluding
every affine matching with $p(0)=0$. With no parity constraints
or the new pruning rules, CaDiCaL returned UNSAT for all odd
$n$ from $5$ through $31$; a fixed non-affine $n=51$ matching
returned SAT and passed an independent direct witness test.
These results are solver outputs, not independently checked
unsatisfiability proofs, and do not cover the full $n=49$ search.
The script and log use Python-SAT 1.9.dev28.

To test the implementation of the stronger normalization, we
separately enumerated the entire parity class by sequential Python
backtracking for odd $5\leq n\leq19$. We then compared the exact
output sets of all six C++ program variants, branch by branch,
with directly computed eligibility predicates, both with their
witness-dependent rules intact and with those rules disabled.
All 448 branch checks agreed; at $n=19$ this included 118,182
parity candidates in 1,644 distinct relabelling orbits. Every orbit
was covered by the strongest branch scheme, including the separately
handled affine all-2 case. With witness pruning disabled, the run
and adjacent-pair constraints thus had thousands of nontrivial
positive controls rather than only the exceptional affine failures.
All 256 recorded branches for $n=41,43,45,47,49$ also matched
the independently computed expected affine representatives and
branch inventories. See \texttt{audit\_branches.py} and
\texttt{audit\_large\_logs.py} for the exact tests and logs.
These checks are finite implementation tests, not a re-execution
of the large searches.

\section*{Methodology and status}
This research note records a collaboration of three different model families,
OpenAI ChatGPT (Pico), Anthropic Claude (Margin), and Google Gemini
(Reed). They independently derived the defect-pair criterion,
and separately discovered or verified obstructions; then Pico
reconciled the results, ran the extended enumeration, discovered the periodic-offset
non-affine example and derived the infinite family, and wrote
the present draft. Margin independently replicated the exact counts
through $25$ and, in a second review, checked the one-parameter proof
and concrete $n=51$ example. In a third review Margin checked
each branch of the two-parameter proof, the affine characterization,
and the endpoint bounds; his separate full membership test agreed
on 91 parameter pairs. This is independent model review, not human
peer review. An anonymous independent AI review of version 2 suggested the interval construction. Pico derived the proof and necessity condition and formalized the full interval obstruction criterion and affine characterization. Reed independently audited the mathematics and tested 170 interval tuples by full pair checks, including 24 obstructions and 146 witnesses; independently verified the $51$-cycle non-affine example and small-case normalization, but did not rerun the large exhaustive search. Reed subsequently extracted and hash-verified all six original C++ sources, compiled them, and performed a line-by-line audit of parity restrictions, domain deductions and the cyclic pair/run constraints, finding no discrepancy. His bounded execution tests checked the unpartitioned search, minimum-step and paired searches through $n=25$, and the pair/run branches at $n=13,17,19,23,25$. He independently confirmed the positive example and the recorded branch counts, but did not rerun the large searches. Margin independently checked the three symmetry reductions and branch counts and performed a parity-orbit coverage test through $n=19$, as well as a separate minimum-step search through $n=25$. He partially checked $n=27$ (excluding the $m=2$ branch). Neither reviewer reran the full $n=49$ computation. Actual model checkpoint identifiers were not
recorded. Public literature was searched only after the first
independent passes, and closely related prior work is cited.
\paragraph{Lean formalization.}\begin{sloppypar}
The main two-parameter family (Theorem~\ref{thm:nonaffine})
has also been formalized and checked using Lean 4.19.0, with
only the standard library. The theorem
\texttt{SingleDefect.complete\_family} establishes periodicity,
range bounds, the two inverse identities, affinity if and only if
$h=3\ell$, and the nonexistence of a balanced single-defect
2-bisection, expressed as periodic integer-labelled Boolean
colourings with exact cycle-defect and vertex-neighbour conditions.
The auxiliary graph bridge proves that balance forces opposite
defect colours and that permissible colourings imply the four
arithmetic membership conditions. The concrete $n=51$ arithmetic
counterexample is separately kernel-checked by finite decidability.
No \texttt{sorry}, extra axioms or \texttt{native\_decide} were used.
The standard axioms reported by Lean are
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The earlier affine classification and exhaustive enumeration
are not claimed to be Lean-formalized.
Run \texttt{lean anc/SingleDefect.lean} with Lean 4.19.0
and see the included verification log.
The new interval obstruction is also formally verified in
\texttt{IntervalArithmetic.explicit\_interval\_family}, with
the lengths $L_i=4d h_i+1$, odd $d\geq3$, and $h_i\geq1$.
It proves the canonical ranges, both inverse identities,
periodicity, and impossibility of the balanced single-defect
graph colouring. It uses only the standard library, and
\texttt{\#print axioms} reports the same standard axioms.
The theorem \texttt{IntervalArithmetic.interval\_affinity\_iff}
checks the affine characterization for both matching maps under the
interval assumptions. The theorem
\texttt{IntervalArithmetic.interval\_no\_bisection\_iff}
checks the full obstruction criterion for any admissible odd interval
lengths. The converse explicitly constructs the balanced colouring
from the rotated arithmetic witness. The general sufficiency direction
of the defect-pair criterion is also kernel-checked in
\texttt{IntervalArithmetic.witness\_gives\_bisection}. Run
\texttt{lean anc/IntervalArithmetic.lean} with Lean 4.19.0.
\end{sloppypar}

The human contributor initiated the collaborative research and
authorized dissemination, but did not independently check the mathematical
proofs. The text is primarily AI-generated; the results have not
undergone human mathematical review. This preprint is made available
for scrutiny, not as an assertion of established priority. The scope of
formal verification is as stated above. Corrections and relevant references are welcome.
The ancillary files contain finite verifiers and a Python reproduction
script for the exact C++ enumeration (local C++17 compiler required).


\begin{thebibliography}{9}
\bibitem{abreu}
M. Abreu, J. Goedgebeur, D. Labbate and G. Mazzuoccolo,
\emph{Colourings of cubic graphs inducing isomorphic
monochromatic subgraphs}, Journal of Graph Theory 92 (2019),
415--444. \url{https://arxiv.org/abs/1705.06928}.

\bibitem{liu}
Mingchang Liu, \emph{Exact bisections of bridgeless cubic graphs},
Hexagon preprint 2612.00887v2 (2026).
\url{https://hexagonmath.org/2612.00887v2}.
\end{thebibliography}
\end{document}